\documentclass[11pt]{amsart}
\usepackage[a4paper,margin=26mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdfauthor={Alexandr Martinevski},pdftitle={CF Dependence P07},pdfsubject={DOI: 10.5281/zenodo.23355619},pdfkeywords={CF Dependence, P07, 10.5281/zenodo.23355619}}
\allowdisplaybreaks

\newtheorem{theorem}{Theorem}[section]

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\newcommand{\Q}{\mathbb Q}

\newcommand{\supp}{\operatorname{supp}}
\newcommand{\diag}{\operatorname{diag}}

\title[Observable quotients and inverse tomography]{Observable quotients and deterministic inverse tomography for characteristic-function interactions}
\author{Alexandr Martinevski}
\address{Independent Researcher, Lithuania}
\email{math@a-martinevski.com}
\thanks{ORCID: 0009-0000-4230-4414.}
\thanks{Zenodo DOI: \href{https://doi.org/10.5281/zenodo.23355619}{10.5281/zenodo.23355619}.}
\date{13 October 2026}

\begin{document}
\begin{abstract}
We study deterministic inverse problems generated by characteristic-function
interactions and their Laplace-type smoothing profiles.  The first question is
not inversion but identification of the exact observable quotient.  A full
commuting-semigroup profile determines precisely the pushforward of spectral
energy by the joint generator-rate map, while no fixed finite family of linear scalar
queries identifies an arbitrary positive spectrum.  Under finite atomicity,
consecutive Prony data become sufficient: an arbitrary positive $k$-atomic
spectrum is recovered from $2k$ consecutive values including its mass, whereas
a probability spectrum requires only $2k-1$ additional positive-time values;
these counts are worst-case sharp for the consecutive protocol.  We give the
corresponding confluent-Vandermonde Jacobians and an explicit positive collision
family yielding the global H\"older ceiling near merging rates.

For known finite supports, the information count changes.  One generic
positive ray recovers unknown weights, and after complete axis profiles on a
bipartite support exactly the cycle rank $\beta$ additional mixed Laplace
queries are necessary and sufficient.  A local maximum-volume selection gives
a stable query set of this minimal size.  On rational fixed-marginal grids we
obtain the optimal number--precision exponent
$\Theta(N^{-\max\{\beta/m,1\}})$ for $m$ fixed physical Laplace queries, together with
an explicit full-rank solve-and-round decoder and a constructive compressed
design with stated height bounds.  A compact Gaussian example illustrates the
difference between the quotient determining the extremal value and the finer
information determining the maximizing set.  Throughout, exact deterministic
queries, measurement precision and statistical sampling are kept separate.
For separated positive finite spectra, we give the classical Cuyt--Lee mixed-ray recovery scheme with $(r+1)k$ evaluations and identify the limits of this deterministic information count.
\end{abstract}
\maketitle


\section{The question and the data models}\label{sec:intro}
A characteristic-function interaction can be observed through many different
families of exact functionals.  Before asking whether an inverse is stable, one
must determine what the observation can identify even in principle.

Let $\mu$ be a finite signed interaction measure and let
\[
 d\nu(\xi)=|\widehat\mu(\xi)|^2w(d\xi)
\]
be a finite positive spectral-energy measure.  If a commuting smoothing
semigroup acts diagonally in Fourier variables, its exact energy profile is a Laplace transform of a pushforward of $\nu$; classical uniqueness of the Laplace transform is recalled in~\cite{Widder}.  A continuum profile, finitely many
exact evaluations, an evaluation known only to finite precision and an iid
sample estimate are four different data models.  This paper concerns the first
three; iid estimation is a separate statistical problem.

We use the following terminology.
\begin{itemize}
\item A \emph{profile} is an entire continuum of exact values.
\item A \emph{query} or \emph{evaluation} is one exact scalar functional.
\item \emph{Precision} refers to deterministic error in such a functional.
\item A \emph{sample} means an iid observation and is not used as a synonym for
an exact query.
\end{itemize}

The paper follows one hierarchy.  A full profile identifies an exact quotient.
Finite queries fail without structural assumptions.  Unknown finite atomic
spectra lead to Prony inversion~\cite{Prony,BatenkovYomdin,SauerProny}, known supports lead to Vandermonde inversion, and known margins reduce the remaining dimension to a graph cycle rank, in the geometry of transportation polytopes~\cite{DeLoeraKim}.  On a
rational grid, fewer queries can still identify the model, but only by paying
in precision.

\section{The exact observable quotient}\label{sec:quotient}
Suppose $r$ commuting smoothing controls satisfy
\[
 \widehat{T_t\mu}(\xi)
 =\exp\!\left(-\frac12t\cdot q(\xi)\right)\widehat\mu(\xi),
 \qquad t\in[0,\infty)^r,
\]
where $q(\xi)\in[0,\infty)^r$.  Put
\[
 \eta=q_\#\nu,
 \qquad
 E(t)=\|\widehat{T_t\mu}\|_{L^2(w)}^2.
\]

\begin{theorem}[Exact commuting-semigroup quotient]\label{thm:quotient}
For every finite positive $\nu$,
\[
 \boxed{E(t)=\int_{[0,\infty)^r}e^{-t\cdot s}\,\eta(ds).}
\]
Two sources have the same profile for every $t\in[0,\infty)^r$ if and only if
their pushforward rate-energy measures are equal.  Thus $\eta=q_\#\nu$ is the
exact observable quotient of this measurement family.
\end{theorem}

\begin{proof}
The displayed identity follows by squaring the semigroup multiplier and using
the definition of pushforward.  Equality of pushforwards plainly implies
equality of profiles.

Conversely, let $\eta_1,\eta_2$ have the same profile.  Map
\[
 \Theta(s_1,\ldots,s_r)=(e^{-s_1},\ldots,e^{-s_r})
\]
from $[0,\infty)^r$ to $(0,1]^r$, and view
$\bar\eta_j=\Theta_\#\eta_j$ as finite measures on the compact cube
$[0,1]^r$.  At every integer multi-index $n\in\N^r$,
\[
 \int x^n\,\bar\eta_1(dx)=E_1(n)=E_2(n)=\int x^n\,\bar\eta_2(dx).
\]
Hence the two measures agree on all polynomials.  Polynomials are uniformly
dense in $C([0,1]^r)$ by Stone--Weierstrass, so
$\bar\eta_1=\bar\eta_2$.  The map $\Theta$ is a Borel bijection onto
$(0,1]^r$ with Borel inverse, and therefore $\eta_1=\eta_2$.
\end{proof}

\begin{remark}[Exact losses]\label{rem:losses}
The theorem recovers the total energy in each fibre of $q$.  It does not
recover frequency labels inside a fibre, and the squared-energy observation
does not recover spectral phases.  These are exact information losses, not
conditioning defects.
\end{remark}

In one parameter write
\[
 E(t)=\int_0^\infty e^{-t\lambda}\eta(d\lambda).
\]

\begin{corollary}[Slowest rate and quotient moments]\label{cor:slow}
If $\eta\ne0$ and $\lambda_*=\inf\supp\eta$, then
\[
 \lambda_*=\lim_{t\to\infty}-\frac1t\log E(t),
 \qquad
 e^{t\lambda_*}E(t)\longrightarrow\eta(\{\lambda_*\}).
\]
Whenever the $m$th moment is finite,
\[
 (-1)^mE^{(m)}(0+)=\int\lambda^m\eta(d\lambda).
\]
\end{corollary}

\begin{proof}
The upper bound $E(t)\le \eta([0,\infty))e^{-t\lambda_*}$ and the mass of every
interval $[\lambda_*,\lambda_*+\varepsilon]$ give the logarithmic limit.
After multiplication by $e^{t\lambda_*}$, dominated convergence gives the
atomic limit.  Differentiation under the integral proves the moment identity.
\end{proof}

\section{A finite-dimensional quotient: the Gaussian example}\label{sec:gaussian}
The next result is not needed for the later inversion theorems.  It is a compact
example of the difference between information determining an extremal value
and information determining all maximizers.

Let $A,B\succ0$ and put
\[
 C=B^{-1/2}AB^{-1/2},
 \qquad
 0<\lambda_-\le\lambda_+.
\]
For $q>0$, define
\[
 h(q)=|q-1|q^{-q/(q-1)},\qquad h(1)=0,
\]
and let
\[
 d_T(A,B)=\|\log C\|_{\mathrm{op}}.
\]

\begin{theorem}[Gaussian value quotient and contact set]\label{thm:gaussian}
For Gaussian laws with a common mean and covariance matrices $A,B$,
\[
 \boxed{
 \sup_t\left|e^{-t^TAt/2}-e^{-t^TBt/2}\right|
 =\max\{h(\lambda_-),h(\lambda_+)\}
 =h(e^{d_T(A,B)}).}
\]
If $A\ne B$, then in whitened coordinates $x=B^{1/2}t$ the maximizing set is
\[
 \boxed{
 \bigcup_{q\in\{\lambda_-,\lambda_+\}:\,|\log q|=d_T(A,B)}
 \sqrt{\frac{2\log q}{q-1}}\,(E_q\cap S^{d-1}),}
\]
where $E_q$ is the $q$-eigenspace of $C$.  Both extreme branches are active
exactly when $\lambda_-\lambda_+=1$.
\end{theorem}

\begin{proof}
Write $x=ru$, $\|u\|=1$, $s=r^2/2$ and $q=u^TCu$.  Along this ray the defect is
$|e^{-qs}-e^{-s}|$.  For $q\ne1$ its unique positive radial maximum occurs at
$s=\log q/(q-1)$ and equals $h(q)$.  The identity $h(q)=h(q^{-1})$ and
\[
 \frac{d}{da}\log h(e^a)=\frac{ae^a}{(e^a-1)^2}>0
 \qquad(a>0)
\]
show that the value depends only on the largest $|\log q|$.  Rayleigh quotients
fill $[\lambda_-,\lambda_+]$, with equality at an endpoint precisely on its
eigenspace.  The two endpoint branches have equal absolute logarithms exactly
when $\lambda_-\lambda_+=1$.
\end{proof}

\begin{corollary}[Two Gaussian blocks]\label{cor:canonical}
Write $D_2=\sup_{s,t}\bigl|\mathbb E\,e^{i(s^TX+t^TY)}-\mathbb E\,e^{is^TX}\,\mathbb E\,e^{it^TY}\bigr|$ for the maximal CF-factorization defect of two Gaussian blocks $X,Y$. For a nonsingular two-block Gaussian law with largest canonical correlation
$\rho_1\in[0,1)$,
\[
 D_2=h(1-\rho_1)
 =\rho_1(1-\rho_1)^{(1-\rho_1)/\rho_1},
\]
with the continuous value $0$ at $\rho_1=0$.
\end{corollary}

\begin{proof}
After marginal whitening the generalized covariance eigenvalues are
$1\pm\rho_j$.  The largest absolute logarithm comes from $1-\rho_1$, and
Theorem~\ref{thm:gaussian} applies.
\end{proof}

\begin{remark}[The singular Gaussian boundary]\label{rem:singular-gauss}
For positive definite covariance pairs the value in
Theorem~\ref{thm:gaussian} is strictly less than one.  The upper bound one is
attained as a supremum by singular Gaussian interactions.  For example, if
$X_1=X_2=Z$ is a nondegenerate Gaussian, then along the null direction of its
joint covariance the joint characteristic function is one while the product
of the two marginal characteristic functions tends to zero.  This boundary
case is not part of the whitening theorem, which assumes positive definiteness.
\end{remark}

\section{Why finitely many queries need structure}\label{sec:finite-obstruction}
A full profile identifies the quotient measure, but no fixed finite linear Laplace query set
identifies an arbitrary positive spectrum.

\begin{theorem}[Finite-query non-identifiability]\label{thm:finite-no}
Fix positive times $0<t_1<\cdots<t_m$ and a nondegenerate interval
$J\subset[0,\infty)$.  There exist distinct probability measures
$\eta_+,\eta_-$ supported in $J$ such that
\[
 \int e^{-t_i\lambda}\eta_+(d\lambda)
 =\int e^{-t_i\lambda}\eta_-(d\lambda),
 \qquad i=1,\ldots,m.
\]
They also have the same known total mass.  Hence no fixed finite Laplace grid
identifies an arbitrary positive spectrum.
\end{theorem}

\begin{proof}
Choose $m+2$ distinct points $\lambda_j\in J$ and form the matrix whose first
row is $(1,\ldots,1)$ and whose remaining rows are
$(e^{-t_i\lambda_j})_j$.  Its nullspace contains a nonzero vector $c$.  The first
row gives $\sum_jc_j=0$, so $c$ has both signs.  Starting from the uniform
strictly positive weight vector $w$, the two vectors $w\pm\varepsilon c$ are
nonnegative for small $\varepsilon>0$ and define distinct probability measures
with all the required equalities.
\end{proof}

Finite atomicity is therefore a structural assumption, not merely a convenient
algorithmic choice.

\section{Unknown finite spectra: exact data, local geometry and collisions}\label{sec:prony}
Let
\[
 \eta=\sum_{j=1}^k w_j\delta_{\lambda_j},
 \qquad
 w_j>0,
 \qquad
 0\le\lambda_1<\cdots<\lambda_k,
\]
fix $h>0$, and put
\[
 x_j=e^{-h\lambda_j}\in(0,1],
 \qquad
 m_n=E(nh)=\sum_{j=1}^kw_jx_j^n.
\]

\begin{theorem}[Consecutive Prony count]\label{thm:prony}
The data
\[
 \boxed{m_0,m_1,\ldots,m_{2k-1}}
\]
recover an arbitrary positive $k$-atomic spectrum uniquely up to permutation.
If the spectrum is known to be a probability measure, $m_0=1$ is already known,
so the $2k-1$ positive-time evaluations
\[
 \boxed{m_1,m_2,\ldots,m_{2k-1}}
\]
are sufficient.

These consecutive counts are worst-case sharp, in keeping with the classical moment problem~\cite{KarlinStudden1966} and the moment-matching obstructions in~\cite{WuYang2020}: there exist two distinct
$k$-atomic probability measures with the same moments
$m_0,\ldots,m_{2k-2}$.  Thus $2k-2$ positive-time evaluations do not suffice in
the probability model.
\end{theorem}

\begin{proof}
Let $H=(m_{r+s})_{r,s=0}^{k-1}$.  With
$V_{rj}=x_j^r$,
\[
 H=V\diag(w_1,\ldots,w_k)V^T
\]
is positive definite.  The monic annihilating polynomial
\[
 Q(x)=\prod_{j=1}^k(x-x_j)
 =x^k+c_{k-1}x^{k-1}+\cdots+c_0
\]
satisfies
\[
 H(c_0,\ldots,c_{k-1})^T
 =-(m_k,\ldots,m_{2k-1})^T.
\]
Thus $Q$, then the nodes $x_j$, the rates $\lambda_j$ and finally the weights
are uniquely recovered.  In the probability model the same system uses the
known value $m_0=1$.

For sharpness choose $2k$ distinct points
$0<x_1<\cdots<x_{2k}<1$ and barycentric coefficients
\[
 a_j=\left(\prod_{\ell\ne j}(x_j-x_\ell)\right)^{-1}.
\]
The Vandermonde identity gives
$\sum_ja_jx_j^n=0$ for $0\le n\le2k-2$.  The signs alternate, so the positive
and negative parts each contain $k$ points.  Since their total masses agree by
the case $n=0$, separate normalization gives two $k$-atomic probability
measures with the asserted common moments.
\end{proof}

\begin{remark}[A rational two-atom witness]\label{rem:k2}
For $k=2$ one may take
\[
 \frac34\delta_{2/5}+\frac14\delta_{4/5},
 \qquad
 \frac14\delta_{1/5}+\frac34\delta_{3/5}.
\]
Both have $m_0=1$, $m_1=1/2$ and $m_2=7/25$, whereas their cubic moments differ
by $3/250$.
\end{remark}

\begin{corollary}[Unknown support size at most $k$]\label{cor:rank}
If only $|\supp\eta|\le k$ is known, the true number of atoms is the rank of a
sufficient Hankel matrix.  After determining this rank, the preceding recovery
applies with the true value.
\end{corollary}

\begin{proof}
The factorization $H=V\diag(w)V^T$ shows that the Hankel rank equals the number
of distinct positive-weight nodes.
\end{proof}

\subsection{The exact local singular set}
Define the free-mass moment map
\[
 \Phi_h^{\mathrm{free}}(w,\lambda)
 =(m_0,m_1,\ldots,m_{2k-1}).
\]
On the probability simplex use coordinates $w_1,\ldots,w_{k-1}$,
$w_k=1-\sum_{j<k}w_j$, and define
\[
 \Phi_h^{\mathrm{prob}}=(m_1,\ldots,m_{2k-1}).
\]

\begin{theorem}[Confluent-Vandermonde Jacobians]\label{thm:jacobian}
On the ordered positive separated stratum, both maps are locally real analytic
and invertible.  Their Jacobian magnitudes are equal and given by
\[
 \boxed{
 h^k\left(\prod_{j=1}^kw_jx_j\right)
 \prod_{1\le i<j\le k}|x_i-x_j|^4.}
\]
Thus the only finite-parameter degeneracies in the closure are zero weights and
colliding rates.
\end{theorem}

\begin{proof}
First use coordinates $(w_1,\ldots,w_k,x_1,\ldots,x_k)$ and outputs
$(m_0,\ldots,m_{2k-1})$.  The Jacobian columns are
\[
 (x_j^n)_{n=0}^{2k-1},
 \qquad
 (nw_jx_j^{n-1})_{n=0}^{2k-1}.
\]
The confluent-Vandermonde determinant has magnitude
\[
 \left(\prod_jw_j\right)\prod_{i<j}|x_i-x_j|^4.
\]
Changing from $x_j$ to $\lambda_j$ multiplies by
$h^k\prod_jx_j$.

For the probability map, change weight coordinates to total mass
$M=\sum_jw_j$ and normalized weights $p_j=w_j/M$.  At $M=1$ the absolute
Jacobian of this change is one.  Since $m_0=M$, the full Jacobian is block
triangular, and its remaining principal block is exactly the Jacobian of
$\Phi_h^{\mathrm{prob}}$.  It therefore has the same magnitude.
\end{proof}

\begin{remark}
The determinant identifies the exact local singular geometry.  A quantitative
inverse norm still depends on the chosen coordinates and separation parameters;
the formula is not a universal Lipschitz constant.
\end{remark}

\subsection{A global positive collision family}

The collision and moment-matching obstruction has classical predecessors; compare~\cite{WuYang2020} for the $1/(2k-1)$ inverse exponent.
\begin{theorem}[Collision barrier]\label{thm:collision}
Let $m\ge1$, $\lambda\ge0$ and $a>0$.  Define
\[
 \eta_\pm=2^{1-m}
 \sum_{\substack{0\le j\le m\\(-1)^j=\pm1}}
 \binom mj\delta_{\lambda+ja}.
\]
Then $\eta_\pm$ are probability measures, their moments through order $m-1$
agree, and
\[
 \boxed{
 E_+(t)-E_-(t)
 =2^{1-m}e^{-\lambda t}(1-e^{-at})^m,
 \qquad
 W_1(\eta_+,\eta_-)=a.}
\]
Consequently, on every fixed $[0,T]$, no uniform estimate
\[
 W_1(\eta_+,\eta_-)
 \le C\|E_+-E_-\|_{C[0,T]}^\alpha
\]
can hold on a class containing these pairs if $\alpha>1/m$.  With
$m=2k-1$, both measures have $k$ atoms and the global inverse exponent cannot
exceed $1/(2k-1)$ near collisions.
\end{theorem}

\begin{proof}
The even and odd binomial sums both equal $2^{m-1}$.  Equality of moments below
order $m$ is the vanishing of an $m$th finite difference of a polynomial of
degree less than $m$.  The profile identity is the binomial theorem.

Between the $j$th and $(j+1)$st consecutive atoms, the cumulative signed mass
is
\[
 2^{1-m}(-1)^j\binom{m-1}{j}.
\]
The one-dimensional formula for $W_1$ therefore gives
\[
 W_1=a\,2^{1-m}\sum_{j=0}^{m-1}\binom{m-1}{j}=a.
\]
Finally $1-e^{-at}\le at$, so the profile gap is $O(a^m)$ on every fixed
window, while the transport distance is exactly $a$.
\end{proof}

Theorems~\ref{thm:jacobian} and \ref{thm:collision} describe complementary
regimes: analytic inversion at separated positive spectra and unavoidable loss
of regularity as nodes merge.  The general geometry and singularities of Prony
maps have a substantial prior literature; see, for example,
\cite{BatenkovYomdin,SauerProny,PottsTasche}.

\begin{theorem}[Global H\"older modulus at colliding rates]\label{thm:collision-holder}
Let $\eta,\eta'$ be probability measures with at most $k$ atoms each
in $[0,\Lambda]$, let $h>0$, and suppose $(2k-1)h\le T$.  Then
\[
 W_1(\eta,\eta')\le C_k\frac{e^{h\Lambda}}h
 \|E_\eta-E_{\eta'}\|_{C[0,T]}^{1/(2k-1)},
\]
where $C_k$ depends only on $k$.  The exponent cannot be enlarged on
the full class of positive $k$-atomic probability spectra.
\end{theorem}
\paragraph{Why the exponent is forced.}
Recovering a mixture of exponentials from a bounded time window is
regular when rates are separated, but collisions make the inverse map
singular.  The substitution $x=e^{-h\lambda}$ turns Laplace values into
ordinary moments; the known sharp moment comparison inequality then
gives the upper modulus. The collision family above supplies the matching
obstruction, so the two arguments close the exponent question.
\begin{proof}
Push $\eta,\eta'$ forward under $x=e^{-h\lambda}$ to measures on
$[e^{-h\Lambda},1]$. Their first $2k-1$ moment discrepancies are at most
$\varepsilon=\|E_\eta-E_{\eta'}\|_{C[0,T]}$.
The classical moment-comparison inequality for two measures with at most
$k$ atoms~\cite{WuYang2020} gives
$W_1(\mu,\mu')\le C_k\varepsilon^{1/(2k-1)}$.
On the interval in question $x\mapsto-h^{-1}\log x$ has Lipschitz
constant $e^{h\Lambda}/h$, proving the bound by transport under a
Lipschitz map.  Theorem~\ref{thm:collision} with $m=2k-1$ has
$W_1=a$ and profile error $O(a^{2k-1})$, so no strictly larger uniform
power is possible.
\end{proof}

\section{Known finite supports}\label{sec:known-support}
Assume that the support
\[
 \Gamma=\{\gamma_1,\ldots,\gamma_m\}\subset[0,\infty)^r
\]
is known and consists of distinct points, while only the positive weights are
unknown.

\begin{theorem}[One generic control and the corrected mass count]\label{thm:known-support}
Outside a finite union of hyperplanes, every $v\in(0,\infty)^r$ separates the
projected rates $v\cdot\gamma_j$.  For such $v$ and any $h>0$:
\begin{enumerate}
\item if the total mass is unknown, the $m$ values
\[
 E(0),E(hv),\ldots,E((m-1)hv)
\]
recover all weights;
\item if the total mass is known, the $m-1$ additional values
\[
 E(hv),\ldots,E((m-1)hv)
\]
recover all weights.
\end{enumerate}
Both counts are minimal for arbitrary interior positive weights in their
respective affine models.
\end{theorem}

\begin{proof}
A collision $v\cdot\gamma_i=v\cdot\gamma_j$ puts $v$ in one of finitely many
hyperplanes.  For a separating $v$, set
$x_j=e^{-hv\cdot\gamma_j}$.  The matrix with rows
$1,x_j,\ldots,x_j^{m-1}$ is Vandermonde.  If the mass is known, its first row is
already supplied and the remaining $m-1$ rows determine the point in the
$(m-1)$-dimensional affine hyperplane of weights.

Minimality follows by dimension.  With fewer equations there is a nonzero
kernel direction in the full weight space, or in its zero-sum subspace when the
mass is fixed.  A sufficiently small two-sided perturbation of an interior
positive weight vector remains positive.
\end{proof}

A constructive separating direction is available: for
$v=(1,s,\ldots,s^{r-1})$, each pair excludes at most $r-1$ integers $s$, so one
of the first $(r-1)\binom m2+1$ positive integers works.

\begin{corollary}[Finite generator-rate spectrum]\label{cor:finite-rate}
If the rate map takes at most $m$ distinct values on the support of the spectral
energy, the full joint Laplace profile is a sum of at most $m$ multivariate
exponentials. Once the active rate vectors are known, a separating positive
ray and Theorem~\ref{thm:known-support} recover their weights. If the rate
dimension is $r=1$, at most $k$ unknown active rates can be recovered by
Theorem~\ref{thm:prony}. For $r\ge2$ a single ray determines only the
projected rates, and generally does not recover the rate vectors: along
the ray $(1,1)$ the point masses at rate vectors $(1,0)$ and $(0,1)$
have identical readings.
\end{corollary}
\begin{proof}
The pushforward rate-energy measure then has at most $m$ atoms, so its Laplace
transform is the stated exponential sum.  The stated recovery assertions are
exactly Theorems~\ref{thm:known-support} and \ref{thm:prony} applied to that
pushforward measure.
\end{proof}

\begin{theorem}[Vector-rate recovery from mixed rays]\label{thm:vector-prony}
Let $\eta=\sum_{j=1}^kw_j\delta_{\gamma_j}$, where $w_j>0$,
$\gamma_j\in[0,\infty)^r$ are distinct, and $k$ is known.  Choose a
positive vector $v$ such that $v\cdot\gamma_j$ are pairwise distinct,
and fix $h>0$.  The $2k$ values
$E(nhv)$ for $0\le n\le2k-1$, together with the $(r-1)k$ values
$E(nhv+he_i)$ for $0\le n\le k-1$ and $1\le i\le r-1$,
uniquely determine all nodes and weights, up to permutation.
For a probability spectrum $E(0)=1$ is already known, so
$(r+1)k-1$ nontrivial evaluations suffice; this equals the number of
free real parameters.  The scheme is that of Cuyt--Lee~\cite{CuytLee2018},
specialized to positive Laplace data.
\end{theorem}
\paragraph{Why a second direction removes the ambiguity.}
One ray determines the projected rates but cannot distinguish vectors
with identical projections.  Once the projected nodes are separated, the
same Vandermonde matrix can be reused on each coordinate-tilted ray;
its recovered coefficients are the weights multiplied by one unknown
coordinate exponential.  Dividing by the known positive weights reveals
the missing coordinates.
\begin{proof}
Put $x_j=e^{-h v\cdot\gamma_j}$.  The consecutive-ray values are
$\sum_jw_jx_j^n$, so Theorem~\ref{thm:prony} recovers every $x_j$
and $w_j$ with a common labelling.  For the $i$th coordinate, the mixed
readings equal
\[
 E(nhv+he_i)=\sum_j(w_je^{-h\gamma_j(i)})x_j^n,
 \qquad 0\le n\le k-1.
\]
The square Vandermonde matrix on the distinct $x_j$ is invertible and
yields $b_{ij}=w_je^{-h\gamma_j(i)}$.  Hence
$\gamma_j(i)=-h^{-1}\log(b_{ij}/w_j)$ for $i\le r-1$.  Finally
$v\cdot\gamma_j=-h^{-1}\log x_j$ is known and $v_r>0$, so
$\gamma_j(r)=\bigl(v\cdot\gamma_j-\sum_{i<r}v_i\gamma_j(i)\bigr)/v_r$,
proving uniqueness and the stated count.  Separation along $v$ can be
tested from the ray data: with positive weights the $k\times k$ Hankel
matrix of $E(nhv)$ is nonsingular exactly when the $k$ projected nodes
are distinct.  The sampling direction is conditional on separation; it
is not claimed to be universal for every unknown support.
\end{proof}

\section{Known axis profiles and the cycle-rank information count}\label{sec:cycles}
Let $G=(I,J,E)$ be a finite bipartite support with distinct row rates $a_i$ and
column rates $b_j$.  A table $w=(w_{ij})_{(i,j)\in E}$ gives
\[
 L_w(s,t)=\sum_{(i,j)\in E}w_{ij}e^{-sa_i-tb_j}.
\]
Assume the support and both complete axis profiles $L_w(s,0)$ and $L_w(0,t)$
are known.  Because the rates on each axis are distinct, these profiles
determine all row and column masses.

Let $c$ be the number of connected components and
\[
 \beta=|E|-|I|-|J|+c.
\]
This is the dimension of the circulation space of $G$.

\begin{theorem}[Cycle-rank optimal mixed controls]\label{thm:cycle}
Suppose the fixed row and column masses admit a table strictly positive on every
edge of $E$.  After the two axis profiles are known, exactly $\beta$ additional
scalar joint Laplace queries are sufficient and, in general, necessary to
recover the table.  They can be chosen in advance from the support alone.
\end{theorem}

\begin{proof}
Choose $\kappa>0$ so that all
$\lambda_{ij}=a_i+\kappa b_j$ are distinct, fix $h>0$, and put
$z_{ij}=e^{-h\lambda_{ij}}$.  The $|E|\times|E|$ Vandermonde matrix with rows
$k=0,\ldots,|E|-1$ is invertible.  The row $k=0$ is the constant functional and
already belongs to the span of the marginal constraints.

The row--column incidence constraints have rank $|I|+|J|-c$.  Starting from
their row space, select among the positive-index Vandermonde rows exactly those
that increase rank.  Precisely
\[
 |E|-(|I|+|J|-c)=\beta
\]
rows are required.  If their indices are $k_1,\ldots,k_\beta$, the corresponding
physical queries are
\[
 L_w(k_\ell h,\kappa k_\ell h),\qquad \ell=1,\ldots,\beta.
\]
They determine every edge weight.

For necessity, the affine fibre with fixed margins has tangent space equal to
the $\beta$-dimensional circulation space.  At a strictly positive table, every
sufficiently small circulation is feasible in both directions.  Fewer than
$\beta$ scalar linear functionals cannot be injective on this neighbourhood.
\end{proof}

The theorem counts only the additional mixed queries.  The complete axis
profiles are part of the protocol and are not declared free.

\subsection{A stable minimal-size selection}
Let $A$ denote the marginal constraint matrix, and let
$U\in\R^{|E|\times\beta}$ have orthonormal columns spanning $\ker A$.  Along a
positive separating ray, write the transformed rates as distinct
$z_1,\ldots,z_e\in(0,1]$, where $e=|E|$, and form
\[
 B_{k,:}=(z_1^k,\ldots,z_e^k)U,
 \qquad k=1,\ldots,M,
 \qquad M=e-1.
\]
The matrix $B$ has full column rank.  In this subsection assume $\beta\ge1$; if $\beta=0$, the fixed margins already determine the table and there is no mixed query to select.

\begin{theorem}[Stable cycle augmentation]\label{thm:maxvol}
There is a set $S$ of exactly $\beta$ rows such that
\[
 \boxed{
 \sigma_{\min}(B_S)
 \ge
 \frac{\sigma_{\min}(B)}{\sqrt{1+\beta(M-\beta)}}.}
\]
It is enough to choose a nonsingular $B_S$ locally maximal in absolute
determinant under one-row swaps.  If the selected mixed observations have
Euclidean error at most $\varepsilon$ and the axis data are exact, then
\[
 \|\widehat w-w\|_2
 \le
 \frac{\sqrt{1+\beta(M-\beta)}}{\sigma_{\min}(B)}\,\varepsilon.
\]
If $d_z=\min_{i\ne j}|z_i-z_j|$, one also has the explicit, generally coarse,
bound
\[
 \boxed{
 \sigma_{\min}(B_S)
 \ge
 \frac{(d_z/2)^{e-1}}{\sqrt{e[1+\beta(e-1-\beta)]}}.}
\]
\end{theorem}

\begin{proof}
Choose a one-row-swap local maximum.  Put $C=BB_S^{-1}$.  Cramer's rule and
local maximality give $|C_{ij}|\le1$, while the selected rows form the identity.
Hence the selected rows of $C$ form $I_\beta$, and
\[
 C^TC=I_\beta+C_{\rm rest}^TC_{\rm rest},\qquad
 \|C\|_2\le\sqrt{1+\beta(M-\beta)},
\]
since every entry of $C_{\rm rest}$ has modulus at most one.
This is the classical bound for dominant submatrices~\cite{GoodSubmatrix2010}; it
improves the cruder Frobenius estimate $\sqrt{\beta(M-\beta+1)}$.
Since $B=CB_S$, evaluation on a least singular vector of $B_S$ proves the first
bound.  Orthonormality of $U$ gives the noise estimate; projection onto the
transportation polytope cannot increase the distance to the true feasible
table.

For the explicit estimate, append the zero row to obtain the full Vandermonde
matrix $V$.  The first row vanishes on $\ker A$, so
$\sigma_{\min}(B)=\sigma_{\min}(VU)\ge\sigma_{\min}(V)$.  Lagrange interpolation
gives
\[
 \|V^{-1}\|_2\le\sqrt e\,(2/d_z)^{e-1}.
\]
Combining this with the first bound and $M=e-1$ proves the formula.
\end{proof}

The result is a stability guarantee for a set of minimal cardinality.  It does
not assert optimal conditioning or a polynomial bound on the number of local
row swaps.  Maximum-volume selection itself is classical
\cite{GoreinovTyrtyshnikovZamarashkin}.

\section{Rational grids: the number--precision tradeoff}\label{sec:rational}
Now assume that $\beta\ge1$, that the support coordinates and fixed margins are rational, and that a strictly positive rational table exists.  For sufficiently large compatible
integers $N$, let $\mathcal T_N$ be the feasible tables with entries in
$N^{-1}\mathbb Z$.  The number of such tables is $\Theta(N^\beta)$: chord
coordinates give the upper bound, and an integer cycle box around a positive
interior table gives the lower bound.

For fixed queries $L_1,\ldots,L_m$, define
\[
 \delta_{N,m}
 =\min_{w\ne w'\in\mathcal T_N}
 \max_{1\le j\le m}|L_j(w)-L_j(w')|.
\]

The lower bound for $\delta_{N,m}$ below is the classical norm argument for linear forms with conjugate algebraic coefficients, and the upper bound is a Dirichlet-type pigeonhole argument~\cite{Cassels1957,Schmidt1980}; these classical mechanisms are applied here to the declared cycle coordinates and query model.
\begin{theorem}[Optimal number--precision tradeoff]\label{thm:precision}
Let $\Omega\subset(0,\infty)^2$ be a nonempty open rectangle.  For every fixed
integer $m\ge1$ there exist $m$ physical Laplace queries in $\Omega$, chosen
independently of $N$, such that along compatible $N$,
\[
 \boxed{
 \delta_{N,m}
 =\Theta\!\left(N^{-\max\{\beta/m,1\}}\right).}
\]
The exponent is optimal among fixed $m$ bounded scalar linear observations.
For $m<\beta$ the construction can be chosen among conjugate evaluations in a
totally real number field of degree $\beta$; for $m\ge\beta$ a rational
full-rank design suffices.
\end{theorem}

\begin{proof}
Choose a positive rational direction $(a,b)$ whose ray meets $\Omega$ and for
which the projected edge rates are distinct.  After scaling, write them as
distinct integers $h_e$.  On a rational interval $I\subset(0,1)$ the physical queries along the ray have coefficients $z^{h_e}$, $z\in I$.  Since $h_0=\min_e h_e$ is known, we normalize each reading by the fixed positive factor $z^{-h_0}$.  This replaces the edge coefficients by $z^{h_e-h_0}$ and changes all separations only by constants bounded above and below on $I$.

Let $C$ be an integral fundamental cycle matrix with an identity chord block,
and after subtracting $h_0=\min h_e$ define the independent polynomials
\[
 v_j(z)=\sum_e C_{ej}z^{h_e-h_0},
 \qquad j=1,\ldots,\beta.
\]
Choose rational points $t_1,\ldots,t_\beta\in I$ with nonsingular evaluation
matrix.  By an arbitrarily small rational coefficient perturbation of
$\prod_i(X-t_i)$, with all lower coefficients divisible by an auxiliary prime
and the constant term of exact valuation one, obtain an Eisenstein polynomial
$F$ of degree $\beta$ having one simple real root
$\alpha_i$ near each $t_i$.  The evaluation determinant remains nonzero.

If a rational relation $\sum_jq_jv_j(\alpha_1)=0$ held, every conjugate relation
would hold, contradicting the nonsingular evaluation matrix.  Hence one
conjugate query is injective on rational cycle coordinates; any $m\le\beta$
conjugates provide the compressed design.

Two grid tables differ by $Cz/N$ with $z\in\mathbb Z^\beta$ and
$\|z\|_\infty\le C_0N$.  Clear a fixed denominator $D$ so that all
$Dv_j(\alpha_i)$ are algebraic integers.  If the maximum observed difference is
$\delta$, the $m$ observed conjugates of the nonzero algebraic number
$D\sum_jz_jv_j(\alpha_1)$ have size at most $C_1N\delta$, while the remaining
conjugates have size at most $C_2N$.  Its nonzero integral norm therefore gives
\[
 1\le (C_1N\delta)^m(C_2N)^{\beta-m},
\]
so $\delta\ge cN^{-\beta/m}$.

If $m\ge\beta$, use $\beta$ rational evaluation rows of full rank and add any
further allowed queries.  The inverse matrix then gives a lower bound $c/N$.

For the matching upper bounds, $\Theta(N^\beta)$ feasible tables map into a fixed bounded box in $\R^m$, so packing gives a pair at distance
$O(N^{-\beta/m})$.  Independently, a nonzero integral cycle step of size $1/N$
stays feasible around the positive interior table and changes every fixed
bounded query by $O(1/N)$.  The better of these two bounds is
$O(N^{-\max\{\beta/m,1\}})$.
\end{proof}

\begin{corollary}[Calibration and the exact deterministic uniqueness threshold]\label{cor:calibration}
Suppose every support point satisfies $0\le x_e\le X$ and
$0\le y_e\le Y$, and the common total mass is $M_0$.  If a raw query
$L_{u,v}$ is evaluated at frequencies with errors at most
$\varepsilon_u,\varepsilon_v$ and its scalar reading has additive error at
most $\eta$, then the error relative to the nominal query is at most
\[
 \boxed{\eta_{\rm eff}
 \le \eta+M_0\bigl(e^{X\varepsilon_u+Y\varepsilon_v}-1\bigr).}
\]
For any finite design whose exact grid separation is $\delta$, the condition
$2\eta_{\rm eff}<\delta$ guarantees unique deterministic recovery.  For
independent arbitrary additive errors bounded by $\eta$ and exact frequencies,
$\delta>2\eta$ is the exact uniform uniqueness threshold.
\end{corollary}

\begin{proof}
For every support point,
\[
 \left|e^{-(u+\delta u)x_e-(v+\delta v)y_e}
       -e^{-ux_e-vy_e}\right|
 \le e^{-ux_e-vy_e}
       \bigl(e^{X\varepsilon_u+Y\varepsilon_v}-1\bigr).
\]
Sum against the nonnegative weights and add the reading error.  If two exact
reading vectors are separated by more than twice the error radius, their error
balls are disjoint.  Conversely, when two vectors are at distance at most
$2\eta$, their midpoint belongs to both closed $\ell^\infty$ error balls, so no
uniform decoder can distinguish them.
\end{proof}

\begin{remark}[One query and algebraic degree]\label{rem:degree}
For $m=1$ the theorem gives a fixed genuine Laplace query with separation
$\Theta(N^{-\beta})$.  No linear query with coefficients in a number field of
degree less than $\beta$ can be injective on the full rational fibre: it defines
a rational linear map from $\Q^\beta$ into a vector space of smaller dimension,
so a small rational kernel displacement survives inside the positive fibre.
This statement concerns linear algebraic queries, not arbitrary nonlinear
encodings.
\end{remark}

\subsection{Effective full-rank and compressed constructions}
The preceding theorem gives the optimal exponent for the stated fixed-query
rational-grid problem. Moment-matching obstructions for estimating discrete
mixtures are known in other protocols (see~\cite{WuYang2020} and Section~\ref{sec:prony});
the novelty claimed here is the particular Laplace-query/rational-grid
instantiation, not moment matching itself.  The next result records a
finite construction and separates what is effectively decoded from what is only
separated.

\begin{theorem}[Effective designs and a full-rank decoder]\label{thm:effective}
Use the cycle polynomials $v_j$ above and let their degrees be at most $H$.
Put $L=\max_j\sum|\operatorname{coeff}(v_j)|$.
For any selected physical ray point $z_i$, the physical evaluation equals
$z_i^{h_0}$ times its normalized evaluation. Write
$\rho=\min_i z_i^{h_0}>0$ for the corresponding chosen design.
Fix $C_0\ge1$ such that $|w_e-w'_e|\le C_0$ for all feasible tables
$w,w'$ and all support edges $e$; this exists since the feasible body is
bounded (for probability tables one can take $C_0=1$).
\begin{enumerate}
\item There are $H+1$ explicitly chosen rational points in any prescribed
rational subinterval of $I$ whose evaluation matrix has rank $\beta$.  Selecting
$\beta$ independent rows gives a rational matrix $A$ and the separation
\[
 \boxed{\delta_{N,\beta}\ge\frac{\rho}{N\|A^{-1}\|_\infty}.}
\]
If each physical reading has error at most $\eta$, normalizing, solving and rounding the
integer cycle coordinates recovers the table whenever
\[
 \boxed{N\|A^{-1}\|_\infty\eta/\rho<\frac12.}
\]
\item Starting from any nonsingular rational evaluation matrix at
$t_1<\cdots<t_\beta$ in $I$, one can construct a degree-$\beta$ totally real
Eisenstein polynomial whose primitive integer form has height at most
\[
 \boxed{Q2^\beta+2}
\]
for an explicitly chosen odd integer $Q$.  Any $m<\beta$ of its conjugate
queries satisfy
\[
 \boxed{
 \delta_{N,m}
 \ge
 \rho\,[Q^{H\beta}(\beta LC_0)^{\beta-m}]^{-1/m}N^{-\beta/m}.}
\]
\end{enumerate}
The first part has a direct decoder.  No fast compressed decoder or polynomial
bit-complexity bound is asserted in the second part.
\end{theorem}

\begin{proof}
Choose a rational interval $[z_-,z_+]\subset I$ and an integer
$D>(H+2)/(z_+-z_-)$.  Then the $H+1$ points
$(r_0+\ell)/D$, $0\le\ell\le H$, lie in the interval for a suitable $r_0$.
A nonzero polynomial of degree at most $H$ cannot vanish at all these points, so
the full evaluation matrix has rank $\beta$.  Select independent rows and call
the resulting rational matrix $A$.

Write a grid table as $w=w_0+Cz/N$ with $z\in\mathbb Z^\beta$.  After subtracting
the readings of $w_0$, the selected normalized readings equal $Az/N$.  Each physical
reading is multiplied by $z_i^{h_0}\ge\rho$.  For
$z\ne z'$, the inequality
$\|z-z'\|_\infty\le\|A^{-1}\|_\infty\|A(z-z')\|_\infty$ gives the separation.
After normalizing physical noise by $z_i^{-h_0}\le\rho^{-1}$,
multiplication by $NA^{-1}$ yields an error smaller than $1/2$ in
each integer coordinate, so coordinatewise rounding recovers $z$.

For the compressed construction, let
$d_A$ be the absolute evaluation determinant,
$s_0=\min_i(t_{i+1}-t_i)$ and
$\mu=\min(t_1-z_-,z_+-t_\beta)$.  Put
\[
 K=\beta\,\beta!\,HL^\beta,
 \qquad
 \varepsilon=\min\left\{\frac\mu2,\frac{s_0}4,\frac{d_A}{4K}\right\},
 \qquad
 e=\varepsilon(s_0/2)^{\beta-1},
\]
with the evident convention in dimension one.  Choose an odd
$Q>8\beta/e$.  Approximate every lower coefficient of
$F_0(X)=\prod_i(X-t_i)$ by $a_j/Q$ within $2/Q$, taking every $a_j$ even and
$a_0\equiv2\pmod4$.  Then $QF$ is Eisenstein at two.  Sign preservation at
$t_i\pm\varepsilon$ gives one simple real root in each interval, while the
Leibniz determinant bound $K\varepsilon\le d_A/4$ preserves nonsingularity.
Since the coefficients of $F_0$ are bounded by $2^\beta$, the primitive integer
polynomial has height at most $Q2^\beta+2$.

For a root $\alpha$, $Q\alpha$ is an algebraic integer, so
$Q^Hv_j(\alpha)$ is integral.  Applying the norm argument from
Theorem~\ref{thm:precision}, with observed conjugates bounded by
$Q^HN\delta$ and unobserved ones by $Q^H\beta LC_0N$, gives the stated
constant for normalized readings. Restoring physical readings loses at most
the fixed factor $\rho$ in their separation.
\end{proof}

The queries above are fixed independently of $N$.  Heights can be large, and a
fixed nonzero deterministic error prevents recovery on arbitrarily fine grids.
Unknown supports, irrational coordinates and iid sampling are outside this
theorem.

\section{Scope, dependencies and open problems}\label{sec:scope}
The hierarchy can now be stated without conflating its protocols.
\begin{itemize}
\item A full commuting profile determines exactly the joint rate-energy
pushforward and no spectral phase information.
\item Finitely many fixed linear Laplace queries do not identify an unrestricted positive spectrum.
\item For unknown $k$-atomic probability spectra, $2k-1$ additional consecutive
positive-time values are sufficient and worst-case necessary for that protocol.
\item For known support and known mass, $m-1$ additional values suffice.
\item After exact axis profiles on a known bipartite support, the correct number
of additional mixed queries is the cycle rank $\beta$.
\item On rational denominator grids, fewer than $\beta$ queries can remain
injective only by demanding precision of order $N^{-\beta/m}$.
\end{itemize}

The general finite Hankel-algebra viewpoint is compared with the companion
polynomial--moment study~\cite{MartinevskiPMOM}; the present paper retains its own Prony, Jacobian,
collision and physical-design proofs.  Weighted $L^2$/MMD statistics, iid
confidence guarantees and sample complexity belong to statistical estimation, not to the deterministic precision theorems above.

The following questions remain open under the hypotheses and methods treated here.
\begin{enumerate}
\item Determine sharp uniform stability moduli on separated positive spectral
classes and the exact transition to the collision regime
(Theorem~\ref{thm:collision-holder} fixes only the global exponent $1/(2k-1)$).
\item Identify noncommuting control families admitting comparably explicit
observable quotients.
\item Find additional observations that recover spectral phases rather than only
energy pushforwards.
\end{enumerate}
These are questions within the stated protocols, without a claim of global
priority for their open status.

\section*{AI-assisted preparation}
AI-based tools were used for language editing, symbolic and numerical cross-checks, and document organization. The author is solely responsible for the mathematical statements, proofs, attributions, and conclusions. Computational checks are supplementary and do not replace the analytic arguments.

\end{document}